\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=150mm,textheight=236mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{graphicx}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\numberwithin{equation}{section}
\DeclareMathOperator{\len}{len}
\newcommand{\Fold}{\mathcal F}
\newcommand{\One}{\mathbf1}
\setlist[enumerate]{label=(\roman*),leftmargin=2.2em,itemsep=.45em,topsep=.4em}
\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\title[Frobenius folding and common specialization]{Frobenius folding and exact defects of common specialization in arithmetic interpolation}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{January 4, 2027}
\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\hypersetup{pdftitle={Frobenius folding and exact defects of common specialization in arithmetic interpolation},pdfauthor={Chunqing Liu, Chuyu Liu},pdfsubject={Arithmetic interpolation and common specialization}}
\begin{document}
\begin{abstract}
We study the local comparison of incomparable divisors in the active-place specialization framework of arithmetic interpolation. A complete system of marked quotients of the original residue object shows that the kernels of two distinct Frobenius-related windows coincide. At the prescribed prime $2$ and micro width $\eta$, their intersection defect has length $\eta\log 2$, disproving the universal zero-defect extension of the local comparison. For every allowed divisor, including internal extended families, we compute the complete comparison at widths at most $\eta$ by folding slopes along Frobenius. The same folded overlap gives a necessary and sufficient zero-defect criterion at every micro width. Over an arbitrary common base we identify the actual denominator of the common quotient for two single steps. For arbitrary multiplicities we prove rectangular lower and upper bounds, with exact formulas when one side has at most one residual request at each normalized type and when the width exceeds the total local interaction cost. The double-window law exhibits nonlinear saturation. All constructions retain the original source, conductor, coefficient equivariance and micro precision. The general intermediate-width value with several residual requests on both sides remains open.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:introduction}

Arithmetic interpolation assigns actual lattices to arithmetic divisors through a transport and specialization construction. At the root, the comparison theorem of \cite[Theorem~16.4]{AI} treats incomparable divisors. At an active local place, the specialization theorem gives pure single-step quotients and their lengths, while the paragraph in \cite[\S17.8, p.~199, after the proof of Corollary~17.9]{AI} leaves the corresponding incomparable comparison open. The difference is substantial: numerical information about the individual quotients does not determine the intersection of their marked kernels in a common source.

We fix one of the two packs of \cite[\S17.1]{AI}, one active place, the original system and conductor, and the layer-zero bulk specialization. For two allowed divisors $g,f$, write $Y_g,Y_f$ for the resulting lattices. Their defect is the actual flat
\begin{equation}\label{eq:intro-defect}
 D_h(g,f)=\frac{Y_g(h)\cap Y_f(h)}{Y_{\max(g,f)}(h)}.
\end{equation}
The first result is a nonzero defect in this original construction. Take $K=\mathbb Q$, $q=3$, $p=2$ and let $\phi$ be arithmetic Frobenius. Setting $g=\One_{(2,4),\sigma}$ and $f=\One_{(1,2),\phi\sigma}$, we obtain, for $0<h\le\eta$,
\[
       Y_g=Y_f,\qquad \len D_h(g,f)=h\log2>0.
\]
See Theorem~\ref{thm:collision}. This example rules out a universal zero-defect extension of the root comparison to local micro precision. The equality here is not merely equality of lengths. We prove that a particular column of marked quotient maps on the residue object $X_h/pX_h$ is an isomorphism (Theorem~\ref{thm:saturation}); the Frobenius-related high and low windows factor through the same component, giving the same kernel.

For general divisors, Frobenius folding sends a request at $(\phi^{-k}\rho,p^kv)$ to $(\rho,v)$, where $1<v<p$. Let $\Omega(g,f)$ be the folded overlap defined in \eqref{eq:omega}. Theorem~\ref{thm:thin} determines the entire directed comparison for all original allowed divisors at $0<h\le\eta$, including lattice inclusion and equality. Moreover, Theorem~\ref{thm:zero} gives
\[
  \min(h,\eta)\Omega(g,f)\le\len D_h(g,f)\le h\Omega(g,f),
  \qquad D_h(g,f)=0\Longleftrightarrow\Omega(g,f)=0.
\]
The vanishing criterion is independent of the width. In particular, if two divisors differ only at a single embedding, binary meet and sum comparisons hold at every micro width (Corollary~\ref{cor:same-embedding}).

At larger widths, folding alone does not specify the exact value. For two legal increments $g=b+\One_{U,\sigma}$ and $f=b+\One_{V,\rho}$ over any common base $b$, if $\rho=\phi^r\sigma$, $0<r\le f_{\rm res}/2$, write $S=V\cap p^{-r}U$. Theorem~\ref{thm:denominator} and Corollary~\ref{cor:window-law} establish
\[
 Y_g+Y_f=Y_{b+\One_{S,\rho}}+pY_b,\qquad
          \len D_h(g,f)=\int_S\min(h,\eta u)\,d\log u.
\]
The structural equality identifies the actual denominator of the common quotient, preserving its marking from the original common source. For arbitrary multiplicities the two residual divisor flags form an actual lattice rectangle. Theorem~\ref{thm:rectangle} proves two-sided bounds from the truncated total, row and column costs. The bounds agree if at each normalized type at least one side has at most one residual request, and also when the width reaches every total local cost (Corollary~\ref{cor:exact-regimes}). In these exact regimes the costs are added before truncation in the width. Losses from earlier rows are controlled through kernel flags in pure sources, so the arguments apply to internal nonstandard flags as well as ordinary finite ones.

\subsection{Relation to the existing framework}

The construction of the lattices, scalar continuation, Frobenius comparison, slope separation and localization by type are due to \cite{AI}. That paper already places quotients in one residue object and counts their capacity in \S14.4, equations~(14.17)--(14.18), and periodizes a rounded tent in \S16.1, equation~(16.2). We use these structural ideas in their stated setting. The new assertions concern the complete marked quotient column for specialized fundamental bands, the resulting kernel collision, the folded comparison of two actual divisors, the all-width zero criterion, and the common-base and rectangular defect formulas.

The category-theoretic localization used here is the exact Serre quotient of an abelian category \cite[Tag~02MS]{Stacks}. The rectangular refinement of two filtrations is classical \cite[Proposition~5]{Lambek}; the new rectangular conclusions concern the Frobenius weights and their accumulated truncation in the actual specialization grid. Observable persistence categories provide related background for quotienting out negligible objects \cite{CCdS}. Frobenius slope filtrations over Robba rings \cite{Kedlaya} and lattice-based tracking of $p$-adic precision \cite{CRV} concern other realizations of slope or lattice data. The statements below use the marked specialization maps and the micro-length of \cite{AI}; their proofs do not identify these categories or import an interval decomposition for arbitrary specialized flats.

Throughout we use the edition of \cite{AI} dated 2 January 2027, at the fixed revision specified in the bibliography, and invoke its theorems with their original hypotheses. No comparison between different packs or different source systems is asserted. Section~\ref{sec:examples} records the exact regimes, their examples and the remaining many-against-many intermediate-width problem.

\section{The fixed specialization framework}\label{sec:framework}

\subsection{Parameters and precision}

We retain the data of \cite[\S\S9.1,17.1]{AI}. The ground field $K$ is an ordinary finite Galois extension of $\mathbb Q$, and $q$ is an ordinary odd prime splitting completely in $K$. The positive infinite parameter $x$ determines the scales
\begin{equation}\label{eq:scales}
 \Lambda=\log x,\qquad t_a=\exp(\Lambda^a),\qquad
 \mathcal R_a=\operatorname{poly}(t_a),\qquad
 M=1000q^2\lfloor\sqrt{x}\rfloor .
\end{equation}
Here $\operatorname{poly}(t)$ is the convex ring of internal reals bounded in absolute value by some standard positive integral power of $t$. The parameter $M$ is denoted by $m$ in \cite[(9.1)]{AI}, and moderate numbers belong to $\mathcal R_6$. We use $j=1$ for the main pack and $j=2$ for the auxiliary pack. Write $\mathfrak m_j$ for the maximal ideal of $\mathcal R_j$ and set $\eta=t_{j+1/2}^{-1}$. Members of $\mathcal R_j$ are controlled, members of $\mathfrak m_j$ are tiny, and a positive controlled element with controlled reciprocal is controlled-positive. We work at precision modulo $\eta\mathfrak m_j$ and read lengths divided by $\eta$ in the ordered residue field $\mathcal R_j/\mathfrak m_j$. A micro width is a positive $h$ such that $h/\eta$ is controlled-positive.

The original coefficient field is $E=K(\zeta_{\ell_0})$, with ring of integers $O$ and degree $n_E=[E:\mathbb Q]\in\mathcal R_1$. Here $\ell_0$ is the prime of \cite[(9.2)]{AI}. Set $d_E=\ell_0|\operatorname{Disc}K|$ and $G=\lfloor t_5^3\rfloor!$. The available levels are the divisors of $G$. Fix an active place above a prime $p\le 2x$ unramified in $K$, the original conductor $N$, the tests and transfers of this pack, and the wide layer-zero pad. With $f_{\rm res}$ the common residue degree at $p$ in $E$, the original choices give
\begin{equation}\label{eq:active}
 p\le 2x,\quad p\nmid d_E N,\quad v(p)=\eta,\quad
 Np\mid G,\quad f_{\rm res}>M\Lambda^{12}.
\end{equation}
Arithmetic Frobenius $\phi$ acts on the local embeddings of $E$. Write $\Sigma$ for this set of embeddings. Every orbit has size $f_{\rm res}$. We use the original correspondence between root and local embeddings. The tests, including all single-embedding tests, are fixed before the divisors vary. For a divisor $d$ write $Y_d(h)$ for the layer-zero recentered bulk lattice of \cite[(17.2) and Theorem~17.1]{AI} and put $X_h=Y_0(h)$. At caps $[0,h]$ a lattice $Y$ represents the object $Y/c_h$, where $c_h$ is the bottom anchor. We suppress $h$ when no confusion is possible.

Write $\|c\|$ for the maximum absolute coordinate of $c\in O$ in the integral basis of \cite[\S9.1]{AI}, which contains $1$. Equivariance means equivariance for the small coefficients in $O$, those satisfying $\log^+\|c\|=o(\Lambda^{20})$ \cite[\S\S9.3--9.4]{AI}. For larger powers on the original labels we will verify membership in the ring of \cite[(17.4)]{AI},
\begin{equation}\label{eq:large-ring}
 \mathcal C=\{c\in O:\log^+\|c\|=o(M\Lambda^{60})\}.
\end{equation}
The restriction to one system is part of every statement. In particular, none of the constructions changes the conductor or substitutes a different pack for one of the two divisors.

\subsection{Allowed divisors and their flags}

\begin{definition}\label{def:divisor}
An allowed divisor is an ordinary finite maximum of basic divisors, or an extended divisor, in the sense of \cite[Definition~16.1, Proposition~16.3]{AI}. A basic divisor is supported on a chosen subset of $\Sigma$, with common formula there
\begin{equation}\label{eq:basic}
 d(\sigma,u)=\left\lceil
       \left(\min_\alpha(a_\alpha+e_\alpha/u)\right)_+
                  \right\rceil .
\end{equation}
The list is nonempty, $|a_\alpha|\le M/20$, $1/4\le|e_\alpha|\le M/20$, and some $e_\alpha$ is negative. The resulting internal step function satisfies $0\le d\le M/100$, vanishes outside $(1,x^2)$, and has an $\mathcal R_1$-bounded number of pieces. In ordinary families the basic lists and outer maxima have a uniform standard size bound. For extended divisors both list sizes may lie in $\mathcal R_1$. The empty maximum is zero. Piece endpoints are disregarded. For $I=(a,c)$ with $1\le a<c\le x^2$, the window $\One_{I,\sigma}$ is basic by the example following \cite[Definition~16.1]{AI}. Write $Y_{I,\sigma}=Y_{\One_{I,\sigma}}$ and put
\begin{equation}\label{eq:degree}
 \deg d=\sum_{\sigma\in\Sigma}\int d(\sigma,u)\,d\log u .
\end{equation}
\end{definition}

A single step increases the multiplicity by one on an open interval at one embedding and changes nothing elsewhere. Both old and new multiplicities are constant on that interval. By \cite[Lemma~16.2]{AI}, every allowed divisor is reached from zero by a flag of such steps with a count in $\mathcal R_1$. Each step admits subdivision at arbitrary internal cuts. At the current precision the number of cuts may lie in $\mathcal R_j$. The size bound on each intermediate formula is independent of this count.

\begin{lemma}\label{lem:minflags}
Allowed divisors are closed under binary minimum. For $b=\min(g,f)$ there are increasing flags from $b$ to $g$ and from $b$ to $f$ consisting of legal single steps. Their changing raw supports are disjoint. All flags may be subdivided simultaneously at the constancy endpoints of the inputs.
\end{lemma}
\begin{proof}
The minimum with zero is zero. Otherwise distribute minimum over the two maxima. For each pair of basic terms, intersect their embedding sets and concatenate their lists in the minimum. Positive part and ceiling commute with minimum. The resulting term is bounded by each parent, and its pieces lie on their common refinement. The height, support and size bounds persist. For $d\ge b$, first subdivide the prefix flag of $d$ at the constancy endpoints of $b$, then take the maximum of each prefix with $b$. Every change is now zero or a legal single step. Discard the zero changes. Nesting for all ordered pairs holds already for the divisor functions. A change toward $g$ is supported where $g>f$, and one toward $f$ where $f>g$.
\end{proof}

\subsection{Structural inputs}

We recall the precise consequences of \cite{AI} needed below. This also fixes the meaning of the categorical operations in the proofs.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Persistence is abelian. Equivariant flats form an abelian subcategory closed under extensions and under kernels and cokernels of morphisms between flats. Length is additive and strictly positive on nonzero flats. Internal sums, images, refinements and flags use common representatives and allowed counts. Counts in $\mathcal R_j$ are allowed because the sum of the errors is bounded in absolute value by the count times a largest absolute error. The same argument sums inequalities by taking positive parts. Lengths add along internal flags. For an internal list of flat subobjects of one flat, consecutive inclusions in one direction imply the endpoint inclusion \cite[Theorem~6.3, \S6.4, Theorem~6.12, Corollary~6.13]{AI}.
\item Shifts $Q\mapsto Q[s]$ are exact. For moderate $s\ge0$, write $\tau^sQ$ for the image of multiplication $Q[s]\to Q$. These images satisfy $\tau^a(\tau^b Q)=\tau^{a+b}Q$. At caps $[0,h]$ one has $\tau^h Q=0$. For a flat, the length of $\tau^sQ$ has a convex representative on every fixed buffer. For a pure flat of width $h$ the two formulas below hold. The kernel formula also holds for any pure object of that width.
\begin{equation}\label{eq:pure}
 \len(\tau^sQ)=\left(1-\frac{s}{h}\right)_+\len Q,
 \qquad
 \ker(\tau^s:Q\longrightarrow Q[-s])
          =\tau^{(h-s)_+}Q .
\end{equation}
These are the cap, shift and purity rules of \cite[\S\S6.7--6.8, Propositions~6.15, 6.16, 6.18, 6.19 and Definition~6.17]{AI}. In a short exact sequence at fixed caps, purity of two terms implies that of the third.
\item The actual bulk lattice $Y_d(h)$ is independent of the bulk position and realizing recipe, is pure, is monotone in the reverse divisor order, and has pure flat quotient $X_h/Y_d(h)$ of length $h\deg d$. A step on $(a,b)_\sigma$ gives a pure flat of length $h\log(b/a)$. For every equivariant persistence subquotient $Q$ of that step,
\begin{equation}\label{eq:slopes}
 \tau^{rb}Q\subseteq\alpha_rQ\subseteq\tau^{ra}Q
 \qquad(r\ge0,\ r/\eta\in\mathcal R_j).
\end{equation}
Here $\alpha_rQ$ is the image of $\alpha(c)$ for a scalar of valuation $r$. Units preserve the subobjects involved, so the image is independent of the choice. At $r=\eta$ we take $c=p$, and $\alpha(p)$ is the actual small integer action. Naturality of the full valuation-ring action on these presentations is used only at a fixed embedding and common conductor \cite[Theorem~11.2(iii), \S13.1]{AI}. The specialization and slope assertions, including the larger ring $\mathcal C$ and uniformly bounded extended families, are \cite[Theorem~17.1 and Corollary~17.9]{AI}.
\item On the initial lattice the original congruence map identifies
\begin{equation}\label{eq:residue}
 J_h=X_h/pX_h\simeq\operatorname{Amb}_h(O/pO),
 \qquad \len J_h=n_Eh\log p .
\end{equation}
Apply \cite[Proposition~9.4(1), (9.10)]{AI} to the initial copower at the chosen width. We have $Np\mid G$ and $p\nmid N$. By \cite[(9.8)--(9.9)]{AI} the wide pad starts at $\tfrac12\log N$, has width $M\Lambda^{60}$ and remains interior after translation by $-\log p$, since $\log N\sim M\Lambda^{80}$. Also $\log p=O(\Lambda)=o(M\Lambda^{60})$, so the shifted pad in the kernel formula may be replaced by the original pad. The kernel is the image $pX_h$ under multiplication on the original label. The initial data have compatible clips \cite[Theorem~8.1 and \S9.3]{AI}. The ambient object at width $h$ on a label $V$ is $c_0(V)/c_h(V)$, a flat of length $h\log |V|$ \cite[Theorem~6.3 and \S6.6]{AI}.
\item Each step is presented, up to shift, as a subquotient of an excitation at conductor $N$ \cite[\S17.6 and (17.14)]{AI}. The enabled component of its initial parameter $t_0 e_\sigma$ has valuation $\sqrt\eta+\eta/(p-1)$ \cite[\S\S17.4,17.6]{AI}. As $p\nmid d_E$, the embedding matrix and its inverse are integral at this place, so this is also the minimum coordinate valuation. Since $p\nmid N$, we may take the common margin $\sqrt\eta/3$ in \cite[(11.2)]{AI}. Moreover $p^{f_{\rm res}}\ge t_{10}^{10}$ by \eqref{eq:active}, as required in \cite[(11.3)]{AI}. The label has controlled log size $n_E\log N$, and $\tau^h$ kills the step. Thus the bounded-scale hypothesis of \cite[\S13.3]{AI} holds.
\end{enumerate}

\subsection{The two actual defects and first clipping}

For the remainder of the paper put
\begin{equation}\label{eq:ABCD}
 \begin{gathered}
 b=\min(g,f),\quad m_*=\max(g,f),\\
 Z=Y_b,\quad A=Y_g,\quad B=Y_f,\quad C=Y_{m_*},\\
 D=(A\cap B)/C,\qquad T=Z/(A+B).
 \end{gathered}
\end{equation}
If $e\le d$, the comparable quotient $Y_e/Y_d$ is the kernel of the epimorphism $X_h/Y_d\to X_h/Y_e$ between pure flats. It is therefore a pure flat. Work inside $X_h/C$ with the subobjects $Y_e/C$ for $e\le m_*$. Their sums and intersections there are flat, as are all quotients in the following exact sequences. This argument does not require flatness of the original lattice objects.

\begin{lemma}\label{lem:defects-clips}
There are natural exact sequences in equivariant flats
\begin{align}
 0&\longrightarrow D\longrightarrow A/C
       \longrightarrow(A+B)/B\longrightarrow0,\label{eq:defect-exact}\\
 0&\longrightarrow D\longrightarrow Z/C
       \longrightarrow (Z/A)\oplus(Z/B)
       \longrightarrow T\longrightarrow0.\label{eq:diagonal-exact}
\end{align}
Consequently
\begin{equation}\label{eq:length-identity}
 \len D=\len T,\qquad
 \len((A+B)/B)=h\sum_\sigma\int(f-g)_+\,d\log u-\len D .
\end{equation}
For every micro width $0<s\le h$, the first clip induces a marked isomorphism
\begin{equation}\label{eq:first-clip}
                  T_s\simeq T_h/\tau^sT_h .
\end{equation}
\end{lemma}
\begin{proof}
The first sequence comes from $a+C\mapsto a+B$. The second uses the diagonal and the difference. Since $m_*-g=(f-g)_+$, the first gives the directed length in \eqref{eq:length-identity}. The equality $m_*-b=(g-b)+(f-b)$ makes the middle lengths of \eqref{eq:diagonal-exact} equal, giving $\len D=\len T$. We infer no isomorphism between $D$ and $T$. For first clipping, the lattice $Y_d(s)$ is represented by $Y_d(h)+c_s$ modulo $c_s$ by \cite[Theorem~17.1(1) and Corollary~17.9]{AI}. Lattice purity gives $Z\cap c_s=\tau^s Z+c_h$ by \cite[(6.16)]{AI}. Since $c_h\subseteq A+B$, modularity gives
\begin{equation}\label{eq:clip-calculation}
 \frac{Z+c_s}{A+B+c_s}
 \simeq\frac{Z}{A+B+(Z\cap c_s)}
 =\frac{Z}{A+B+\tau^sZ}
 \simeq T_h/\tau^sT_h .
\end{equation}
Every arrow is induced by the original projection. The same calculation for $Y_e/Y_d$ with $e\le d$ gives its first clip as the quotient by its $\tau^s$ image, naturally for maps induced by inclusion. The computation uses neither purity of $T_h$ nor commutation of clipping with general intersections.
\end{proof}

\section{Separation, folding and marked residue saturation}\label{sec:residues}

Two equivariant flats are disjoint if they have no isomorphic nonzero subquotients in equivariant flats \cite[\S13.3]{AI}.

\begin{lemma}[Separation including contact]\label{lem:separation}
Consider two actual single-step flats, possibly over different admissible bases and at different micro widths. At one embedding, disjoint open slope intervals give disjoint flats. Different Frobenius orbits always give disjoint flats. For $\sigma'=\phi^r\sigma$ with $r$ an internal integer satisfying $0<r\le f_{\rm res}/2$, compare the interval at $\sigma$ divided by $p^r$ with the unchanged interval at $\sigma'$. Disjoint interiors in this comparison imply disjointness. In both interval tests the conclusion still holds for overlap of zero logarithmic mass in the residue field, including endpoint contact. It holds also for moderate shifts and equivariant flat subquotients.
\end{lemma}
\begin{proof}
At width $h$ take a step $Q$ and put $a_0=\lceil h/\eta\rceil$. For $0\le i\le a_0$ set $F_i=\operatorname{im}\alpha(p^i)$. The internal family and multiplicativity of the action of \cite[Theorem~11.2(iii)]{AI} give an internal flag nested for every ordered pair of indices. Since $v(p^{a_0})=a_0\eta\ge h$ and every lower slope is at least one, \eqref{eq:slopes} gives $F_{a_0}=0$. For $i<a_0$ we have $pF_i=F_{i+1}$. These powers act on the single-step presentation. No smallness assumption on $p^i$ as a label coefficient is needed. Every grade is killed by $p$ and inherits bounded scale and the slope bounds. Apply \cite[Proposition~13.3, Theorem~13.4, Lemma~13.5]{AI} to the two flags. Their product count belongs to $\mathcal R_j$. This proves the claim for a strict gap in the residue field, with the first slopes divided by $p^r$ in the stated orientation, and for different orbits.

For the remaining cases write $P=p^r$, with $P=1$ at one embedding. If $P>2x^2$ the transformed first interval ends below $1/2$ and the second starts at or above $1$. Otherwise $P$ is controlled. A raw window of tiny width has zero normalized length and can be discarded. For the two remaining windows, overlap of tiny logarithmic mass in the comparison coordinates has tiny ordinary width there, since $dv\le x^2\,d\log v$ on the overlap. It therefore has tiny width in either raw coordinate as well. Neither window can be contained in the other after rescaling.

From the facing endpoint of the unscaled interval cut a strip of any sufficiently small controlled-positive raw width $\epsilon$. By \cite[Lemma~16.2]{AI} this gives an actual two-step flag. The retained interval is now strictly separated. On a common flat subquotient its induced grade vanishes, and the other grade has length at most $h\epsilon$, where $h$ is the width of the cut step. A positive normalized length would be contradicted by choosing a smaller positive residue for $\epsilon$. Common-cap embeddings and shifts preserve the argument by \cite[\S6.7]{AI}.
\end{proof}

\subsection{Normalized types}

Put $K_0=\lfloor\log_p x^2\rfloor$ and extend all divisor functions by zero outside their support. Define Frobenius folding and normalized integration by
\begin{align}
 (\Fold d)(\rho,v)&=\sum_{k=0}^{K_0}d(\phi^{-k}\rho,p^kv),
                         &&1<v<p,\label{eq:fold}\\
 \mathcal I(\psi)&=\sum_{\rho\in\Sigma}\int_1^p
                       \psi(\rho,v)\,d\log v.\label{eq:fold-integral}
\end{align}
This definition also applies to the numerical functions $(g-f)_+$ and $(f-g)_+$. Neither they nor a folded function are assumed to be realizable divisors. A folded count can exceed the original height bound. The change $u=p^kv$ preserves logarithmic measure, and $\rho\mapsto\phi^{-k}\rho$ permutes the embeddings. Hence $\deg d=\mathcal I(\Fold d)$.

Partition $(1,p)$ at the normalized constancy endpoints of the inputs at all embeddings and at the normalized cutoff for $x^2$. A type is $\xi=(\rho,I)$, where $I=(a,b')$ is an open cell. Write $\mu(I)=\log(b'/a)$. At $\phi^{-k}\rho$ an actual step on $p^kI$ has type $\xi$. Take as its type class the equivariant flat subquotients of all such actual steps, up to isomorphism and moderate shifts, allowing the relevant widths and bases.

To see disjointness across types, orient two embeddings in the same orbit as $\sigma'=\phi^r\sigma$ with $0\le r\le f_{\rm res}/2$. The intervals $p^{k-r}I$ and $p^{k'}I'$ can overlap only if $k-r=k'$ and $I=I'$. This forces $\phi^k\sigma=\phi^{k'}\sigma'$. Conversely, since $f_{\rm res}>2K_0$, this embedding equality forces $k-r=k'$. Now apply Lemma~\ref{lem:separation}, also for distinct orbits.

The type classes are hereditary and shift-stable. By \cite[Proposition~13.6]{AI}, objects carrying type flags form a Serre subcategory, with additive type lengths $\ell_\xi$. For flat subobjects $U,V$ of one flagged flat, write
\begin{equation}\label{eq:local-order}
 U\subseteq_\xi V\quad\Longleftrightarrow\quad
       \ell_\xi((U+V)/V)=0.
\end{equation}
This is inclusion under the exact Serre quotient at $\xi$. Consecutive local inclusions in an internal list imply the endpoint inclusion. On objects carrying only type $\xi$ the functor is faithful, so a local inclusion is an actual inclusion. These statements are used only on flagged flats, never directly on a generally nonflat lattice source.

The initial partition counts lie in $\mathcal R_1$. To reach any controlled-positive mesh bound $\epsilon$, we may add a uniform grid with at most $1+\lceil p/\epsilon\rceil$ further cuts, a count in $\mathcal R_j$. Each intermediate prefix has a separate formula of uniformly bounded size by \cite[Lemma~16.2]{AI}. The corresponding internal families are covered by \cite[Corollary~17.9]{AI}.

\begin{theorem}[Marked residue saturation]\label{thm:saturation}
Let $a\ge1$, $pa\le x^2$, and let $0<h\le\eta a$ be a micro width. For every $\rho\in\Sigma$ put $Q_\rho=X_h/Y_{(a,pa),\rho}(h)$. Then the actual quotient column
\begin{equation}\label{eq:saturation}
        J_h\longrightarrow\bigoplus_{\rho\in\Sigma}Q_\rho
\end{equation}
is an isomorphism in equivariant flats. The same is true after any allowed subdivision of the band, using all embeddings and all subwindows.
\end{theorem}
\begin{proof}
By \eqref{eq:slopes}, $pQ_\rho\subseteq\tau^{\eta a}Q_\rho=0$, so each specified projection factors through $J_h$. The internal quotient column exists by \cite[Proposition~6.7]{AI} since the count $n_E$ is allowed in both packs. For two distinct embeddings in one orbit the first band divided by a positive power of $p$ ends at or below $a$. Thus the targets are pairwise disjoint by Lemma~\ref{lem:separation}. The image of \eqref{eq:saturation} is flat and projects onto every factor. By \cite[Lemma~13.7]{AI} it is the direct sum of its coordinate intersections, so it is the entire target. The factor lengths sum to $n_Eh\log p=\len J_h$, forcing zero kernel. The same argument with the original subwindow projections applies to any allowed subdivision because disjointness and the sum of lengths are preserved.
\end{proof}

\begin{corollary}[Equality of marked window kernels]\label{cor:window-kernels}
Let $I=(a,b')$ with $1\le a<b'\le pa$. Let $r\ge1$ be an internal integer with $p^rb'\le x^2$, and let $0<h\le\eta a$ be a micro width. Then for every $\sigma\in\Sigma$,
\begin{equation}\label{eq:kernel-equality}
              Y_{p^rI,\sigma}(h)=Y_{I,\phi^r\sigma}(h).
\end{equation}
\end{corollary}
\begin{proof}
We have $pa\le x^2$ and $r\le K_0<f_{\rm res}/2$. Refine $(a,pa)$ at $b'$, omitting an empty remainder. Let $Q'=X_h/Y_{p^rI,\sigma}$ and $Q=X_h/Y_{I,\phi^r\sigma}$. The high-window quotient $Q'$ is killed by $p$, so its quotient map factors through $J_h$. In Theorem~\ref{thm:saturation} every factor except $Q$ is disjoint from $Q'$. Indeed, for a forward distance $0\le s<r$ the transformed interval $p^{r-s}I$ starts at or above $pa$. For $s>r$ it ends at or below $a$, and at $s=r$ only $I$ survives. In the reverse orientation the divided basic band ends at or below $a$. Distinct orbits are already separated.

Every restriction to another factor has zero image, since the image would be a common flat subquotient. The matrix rule of \cite[Proposition~6.7]{AI} now factors the given map through the specified projection onto $Q$. The induced map $Q\to Q'$ is epic between flats of the same length $h\mu(I)$, hence invertible. The original maps from $X_h$ therefore have equal kernels.
\end{proof}

\begin{theorem}[An actual nonzero intersection defect]\label{thm:collision}
In the original system with $K=\mathbb Q$, $q=3$, an active place above $p=2$, and $\rho=\phi\sigma$, set
\begin{equation}\label{eq:collision-input}
        g=\One_{(2,4),\sigma},\qquad f=\One_{(1,2),\rho}.
\end{equation}
For either fixed pack and every micro width $0<h\le\eta$,
\begin{equation}\label{eq:collision}
 Y_g=Y_f,\qquad
 D=Y_g/Y_{\max(g,f)},\qquad
 \len D=h\log2,\qquad \len((Y_g+Y_f)/Y_f)=0 .
\end{equation}
In particular, at $h=\eta$ we have $\len D/\eta=\log2>0$.
\end{theorem}
\begin{proof}
The prime $3$ splits in $\mathbb Q$ and $2$ is unramified there, so $q=3$ and the active prime $p=2$ are allowed. The orbit bound in \eqref{eq:active} gives $\sigma\ne\rho$. Both windows are basic divisors since $4<x^2$. Corollary~\ref{cor:window-kernels} with $a=1$, $b'=2$ and $r=1$ gives the equality of the actual kernels. The maximum has degree $2\log2$, while either window has degree $\log2$. The specialization length formula and \eqref{eq:defect-exact} now give \eqref{eq:collision}. Strict positivity in the ordered residue field proves that this actual defect is nonzero.
\end{proof}

\section{Complete short-width comparison and all-width vanishing}\label{sec:comparison}

Define the folded overlap by
\begin{equation}\label{eq:omega}
 \Omega(g,f)=
 \mathcal I\!\left(
   \min\{\Fold((g-f)_+),\Fold((f-g)_+)\}
            \right).
\end{equation}
It is nonnegative in the ordered residue field. Pointwise cancellation before folding gives the identity
\begin{equation}\label{eq:omega-identity}
 \min\{\Fold((g-f)_+),\Fold((f-g)_+)\}
      =\Fold m_*-\max(\Fold g,\Fold f).
\end{equation}

\begin{theorem}[Complete folded comparison]\label{thm:thin}
For all allowed ordinary or extended divisors and uniform internal families, in either fixed pack, let $0<h\le\eta$ be a micro width. Then
\begin{align}
 \len D&=h\Omega(g,f),\label{eq:thin-defect}\\
 \len((Y_g+Y_f)/Y_f)
     &=h\mathcal I\bigl((\Fold f-\Fold g)_+\bigr),\label{eq:thin-directed}\\
 \len\bigl(X_h/(Y_g\cap Y_f)\bigr)
     &=h\mathcal I\bigl(\max(\Fold g,\Fold f)\bigr).\label{eq:thin-meet}
\end{align}
\end{theorem}
\begin{proof}
Use the common type partition of Section~\ref{sec:residues}, including the constancy endpoints of $g,f,m_*$. At $\xi=(\rho,I)$ let $n_d(\xi)$ denote the constant value of $(\Fold d)(\rho,v)$ for $v\in I$, and put $c_\xi=h\mu(I)$. Refine the prefix flag for $d$ at the pullbacks of all cell boundaries. At exponent $k$ exactly $d(\phi^{-k}\rho,p^kv)$ steps occur on the corresponding raw cell. Thus the induced flag on $U_d=X_h/Y_d$ gives
\begin{equation}\label{eq:type-length}
                   \ell_\xi(U_d)=n_d(\xi)c_\xi .
\end{equation}
Every graded step is killed by $p$, because its lower slope is at least one and $h\le\eta$. Theorem~\ref{thm:saturation} on $(1,p)$, subdivided into the type cells, gives
\begin{equation}\label{eq:thin-capacity}
                        \ell_\xi(J_h)=c_\xi .
\end{equation}

We first verify the powers used on a whole divisor quotient. Put $L_0=(K_0+1)\lfloor M/100\rfloor$. Every type count is at most $L_0$, and
\begin{equation}\label{eq:power-bound}
 L_0\log p
 \le \frac{M}{100}(2\log x+\log p)
 =O(M\Lambda)=o(M\Lambda^{60}).
\end{equation}
For every internal integer $0\le a\le L_0$, multiplication by $p^a$ thus acts on the original labels through $\mathcal C$. It stabilizes the lattices in the divisor flags and commutes with the small coefficients. For all $0\le a\le a'\le L_0$, the identity $p^{a'-a}p^a=p^{a'}$ holds on the labels and descends to the quotients. This range of powers is independent of the powers on individual step presentations in Lemma~\ref{lem:separation}.

For an internal integer $n_d(\xi)\le r\le L_0$, we claim that $\ell_\xi(p^rU_d)=0$. Write the actual descending step flag as $F_0=U_d\supseteq\cdots\supseteq F_t=0$. Let $a_i$ count the type-$\xi$ steps through index $i$ and set $V_i=p^{r-a_i}F_i$. This is an internal list of flat subobjects of $U_d$. At a type-$\xi$ step, $a_i=a_{i-1}+1$ and $pF_{i-1}\subseteq F_i$ give $V_{i-1}\subseteq V_i$. At another step the exponents agree, and $V_{i-1}/V_i$ is a quotient of the different-type grade $F_{i-1}/F_i$. Thus $V_{i-1}\subseteq_\xi V_i$ also in this case. Apply the endpoint rule of \cite[Proposition~13.6]{AI} to the list, whose endpoints are $p^rU_d$ and zero. We obtain
\begin{equation}\label{eq:type-annihilation}
          p^rU_d\subseteq_\xi0 .
\end{equation}

Let $Q^\cap$ be the image of the actual diagonal $X_h\to U_g\oplus U_f$, equivalently $X_h/(Y_g\cap Y_f)$. It is a flagged flat as the image of $U_{m_*}\to U_g\oplus U_f$. Fix $\xi$ and put $r=\max(n_g(\xi),n_f(\xi))$. Since $p^rQ^\cap$ embeds in $p^rU_g\oplus p^rU_f$, \eqref{eq:type-annihilation} gives $\ell_\xi(p^rQ^\cap)=0$. For $r>0$, the internal flag
\begin{equation}\label{eq:digit-flag}
       Q^\cap\supseteq pQ^\cap\supseteq\cdots\supseteq p^rQ^\cap
\end{equation}
is nested for every ordered pair of indices by label multiplication. For $0\le i<r$, compose $X_h\twoheadrightarrow Q^\cap$ with multiplication by $p^i$ onto its image and passage to $p^iQ^\cap/p^{i+1}Q^\cap$. This epimorphism kills $pX_h$ and thus factors through $J_h$. Each grade therefore has type-$\xi$ length at most $c_\xi$. The two projections from $Q^\cap$ are epic, so
\begin{equation}\label{eq:sharp-capacity}
 r c_\xi\le\ell_\xi(Q^\cap)
      =\sum_{i=0}^{r-1}\ell_\xi(p^iQ^\cap/p^{i+1}Q^\cap)
      \le r c_\xi .
\end{equation}
For $r=0$, the inclusion in $U_g\oplus U_f$ gives zero type length directly. All sums use the allowed count and the internal representative rule; no splitting of a general divisor flag has been assumed. The kernel of $U_{m_*}\to Q^\cap$ is $D$. Subtracting \eqref{eq:sharp-capacity} from \eqref{eq:type-length} and summing over types gives \eqref{eq:thin-defect} and \eqref{eq:thin-meet}. Equation~\eqref{eq:length-identity} gives \eqref{eq:thin-directed}.
\end{proof}

\begin{remark}\label{rem:single-residue-power}
A second proof of the upper bound in \eqref{eq:sharp-capacity} uses a single residue modulus. For an internal integer $0\le r\le L_0$, the bounds $p\le2x$ and $L_0<t_5^{1/2}$ give $Np^r\mid G$ \cite[\S9.1, after (9.5)]{AI}. The pad translated by $-r\log p$ remains interior and $r\log p=o(M\Lambda^{60})$ by \eqref{eq:power-bound}. Thus \cite[Proposition~9.4(1)]{AI} identifies $J_{h,r}=X_h/p^rX_h$ with the ambient object on $O/p^rO$. For $0\le i<r$, multiplication by $p^i$ identifies $O/pO$ with the grade $p^iO/p^{i+1}O$ of the label flag $(p^iO/p^rO)_{0\le i\le r}$. Exactness on labels \cite[Theorem~6.3(4)]{AI} gives an equivariant flag with $r$ grades isomorphic to $J_h$. Hence $\ell_\xi(J_{h,r})=r c_\xi$. The canonical epimorphism $J_{h,r}\to Q^\cap/p^rQ^\cap$ gives the upper bound by \eqref{eq:type-annihilation}. Only the residue modulus varies. The transport conductor stays $N$.
\end{remark}

\begin{corollary}[Order and equality of actual lattices]\label{cor:order}
Under the width hypothesis of Theorem~\ref{thm:thin},
\begin{align}
 Y_g\subseteq Y_f
 &\quad\Longleftrightarrow\quad
   \mathcal I((\Fold f-\Fold g)_+)=0,\label{eq:inclusion-test}\\
 Y_g=Y_f
 &\quad\Longleftrightarrow\quad
   \mathcal I(|\Fold g-\Fold f|)=0,\label{eq:equality-test}\\
 \len\bigl(X_h/(Y_g+Y_f)\bigr)
 &=h\mathcal I(\min(\Fold g,\Fold f)).\label{eq:sum-length}
\end{align}
Equivalently, inclusion holds precisely when $n_g(\xi)\ge n_f(\xi)$ on each cell of positive residual logarithmic mass. Equality holds precisely when the counts agree on all those cells.
\end{corollary}
\begin{proof}
The quotient in \eqref{eq:thin-directed} vanishes exactly when $Y_g\subseteq Y_f$. Apply this in both directions for equality. A positive count difference is at least one. Thus it contributes positive residue on a cell of positive residual mass. Contributions from cells of tiny mass sum to zero in the residue field by the uniform bound $L_0$ and the allowed count rule. Finally $X_h/(Y_g+Y_f)$ is the cokernel of $Q^\cap\hookrightarrow U_g\oplus U_f$ by the difference map. Subtract \eqref{eq:thin-meet} from $\len U_g+\len U_f$ to obtain \eqref{eq:sum-length}.
\end{proof}

\begin{theorem}[Zero defect at every micro width]\label{thm:zero}
For every allowed pair and every micro width $h$,
\begin{equation}\label{eq:all-width-bounds}
       \min(h,\eta)\Omega(g,f)\le\len D_h(g,f)
                                \le h\Omega(g,f).
\end{equation}
In particular, in the original micro-precision category,
\begin{equation}\label{eq:zero-criterion}
 D_h(g,f)=0
 \quad\Longleftrightarrow\quad\Omega(g,f)=0
 \quad\Longleftrightarrow\quad
 Y_g(h)\cap Y_f(h)=Y_{m_*}(h).
\end{equation}
\end{theorem}
\begin{proof}
Put $s=\min(h,\eta)$. Theorem~\ref{thm:thin} and Lemma~\ref{lem:defects-clips} yield $\len T_s=s\Omega(g,f)$ and $T_s\simeq T_h/\tau^sT_h$. This epimorphism gives the lower bound. For the upper bound use the convex shift-length profile of the flat $T_h$, which is killed by $\tau^h$. Its chord from $0$ to $h$ gives
\begin{equation}\label{eq:convex-criterion}
 \len(\tau^sT_h)\le(1-s/h)\len T_h,\qquad
      (s/h)\len T_h\le\len T_s=s\Omega(g,f).
\end{equation}
The ratio $s/h$ has controlled reciprocal, so division is valid at this precision. Use $\len T_h=\len D_h$ for \eqref{eq:all-width-bounds}. Strict positivity of length and the positive residue of $s/\eta$ prove \eqref{eq:zero-criterion}. No purity of $T_h$ is used.
\end{proof}

Vanishing is therefore independent of the micro width in a fixed pack. On every type of positive residual logarithmic mass, consider the list
\[
 \bigl(g(\phi^{-k}\rho,p^kv)-f(\phi^{-k}\rho,p^kv)\bigr)_{0\le k\le K_0}.
\]
The criterion requires that for each such type its entries be all nonnegative or all nonpositive. Indeed both signs on a single such type give positive overlap. The converse follows by the same allowed count estimate as in Corollary~\ref{cor:order}. For general internal families it is the ordered residue field that determines zero mass.

\begin{corollary}[Binary local comparison at one embedding]\label{cor:same-embedding}
Let $g,f$ be allowed divisors whose differences are confined to one fixed embedding $\sigma$. Their common values at other embeddings need not vanish. Then at every admissible micro width $h$,
\begin{align}
 Y_g\cap Y_f&=Y_{m_*},&
 Y_g+Y_f&=Y_b,\label{eq:same-embedding-meets}\\
 \len((Y_g+Y_f)/Y_f)&=h(\deg m_*-\deg g).
 \label{eq:same-embedding-cost}
\end{align}
\end{corollary}
\begin{proof}
At a fixed normalized position $(\rho,v)$, a nonzero difference can occur only at an index $k$ with $\rho=\phi^k\sigma$ and $0\le k\le K_0$. There is at most one such index since $f_{\rm res}>2K_0$, and the two positive differences cannot both be nonzero at that index. Hence the integrand in \eqref{eq:omega} vanishes. Theorem~\ref{thm:zero} gives $D_h(g,f)=0$ and thus the asserted meet equality. By Lemma~\ref{lem:defects-clips}, its equal-length flat common quotient $T=Y_b/(Y_g+Y_f)$ also vanishes, giving the sum equality. Formula~\eqref{eq:length-identity} yields the directed length.
\end{proof}

\begin{corollary}[Concavity in the width]\label{cor:concavity}
Fix the two divisors in the same system and fix a micro width $h$. For micro widths $s\le h$ put $\delta(s)=\len D_s(g,f)$ and extend the numerical function by $\delta(0)=0$. Then $\delta(s)/\eta$ is a well-defined nondecreasing concave function of the residue of $s/\eta$ on the interval from zero to the residue of $h/\eta$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:defects-clips}, for all these widths, including the numerical endpoint,
\begin{equation}\label{eq:concavity-identity}
 \delta(s)=\len T_h-\len(\tau^s T_h).
\end{equation}
The images on the right decrease by inclusion. On a fixed buffer the second length has a convex representative with Lipschitz constant $n_E\log N$ by \cite[Proposition~6.16]{AI}, since $T_h=Z/(A+B)$ is presented on the original label $O/NO$. This constant is controlled. Thus changing $s/\eta$ by a tiny amount changes $\delta(s)/\eta$ by a tiny amount as well. Every positive residue in the indicated interval has a lift of the form $s/\eta$ with $0<s\le h$ a micro width. The constant minus the convex representative gives the concavity inequality for these lifts and for zero. Dividing by $\eta$ and taking residues preserves the inequality, since the weights of a chord belong to $[0,1]$.
\end{proof}

\section{Residue capacity over a common base}\label{sec:base}

\begin{proposition}\label{prop:base-capacity}
Let $b$ be any allowed divisor and $Z=Y_b(h)$. For every type cell $\xi=(\rho,I)$ in an adapted partition, the actual quotient $Z/pZ$ is a flagged flat and
\begin{equation}\label{eq:base-capacity}
 \ell_\xi(Z/pZ)=h\mu(I),\qquad
 \frac{Z}{pZ+\tau^w Z}\simeq
 \frac{Y_b(w)}{pY_b(w)}\quad(0<w\le h).
\end{equation}
Here $w$ is a micro width, and the isomorphism respects the quotient maps from $Z$.
\end{proposition}
\begin{proof}
First let $b=0$. Set $a_0=\lceil h/\eta\rceil$ and $w=h/a_0$. Then $0<w\le\eta$ is a micro width since $\eta/w\le1+\eta/h$. On the residue label $W=O/pO$, use the actual cap flag of \eqref{eq:residue},
\begin{equation}\label{eq:cap-flag}
 F_i=c_{iw}(W)/c_h(W)\quad(0\le i\le a_0),\qquad
 F_i/F_{i+1}\simeq J_w[iw]\quad(0\le i<a_0).
\end{equation}
The anchors are nested for every ordered pair of indices. Their intervals are flat by the ambient rank formula. Theorem~\ref{thm:saturation} supplies the marked column for $(1,p)$ at width $w$, subdivided by the chosen cells. On each grade use its shift by $iw$ and pull back the ordered partial sums. The refinement is internal and its count is an allowed product. Additivity gives $\ell_\xi J_h=a_0w\mu(I)=h\mu(I)$.

For general $b$, put $Q=X_h/Z$. Since $p\nmid N$, multiplication by $p$ is an automorphism of the ambient object on $O/NO$. Its restriction to each stable lattice is monic in persistence, although its inverse need not preserve the lattice. Apply the snake lemma \cite[Tag~010H]{Stacks} to multiplication by $p$ on $0\to Z\to X_h\to Q\to0$. We get
\begin{equation}\label{eq:snake-base}
 0\longrightarrow Q[p]\longrightarrow Z/pZ
 \longrightarrow J_h\longrightarrow Q/pQ\longrightarrow0.
\end{equation}
A prefix flag for $b$ gives $Q$ a type flag. The kernel and cokernel of $p$ on $Q$ have equal lengths at each type. The kernel of $J_h\to Q/pQ$ is a flagged flat, and \eqref{eq:snake-base} realizes $Z/pZ$ as its extension by $Q[p]$. Thus $Z/pZ$ is a flagged flat with the asserted capacity.

Finally let $w\le h$ be any micro width. In common caps $Y_b(w)=Z+c_w$ and $pc_w=c_w$. The kernel of $Z\to(Z+c_w)/(pZ+c_w)$ is $pZ+(Z\cap c_w)=pZ+\tau^wZ$ modulo the bottom anchor, by purity of $Z$. This proves the marked isomorphism in \eqref{eq:base-capacity}.
\end{proof}

\begin{remark}\label{rem:flag-not-split}
This flag cannot generally be replaced by a direct sum of $p$-killed single steps with upper slope at most $x^2$. At the legal width $h=2\eta x^2$, ambient purity gives
\begin{equation}\label{eq:no-wide-split}
 pJ_h=0,\qquad
 \len(\tau^{\eta x^2}J_h)=\eta x^2 n_E\log p>0 .
\end{equation}
Every such single step killed by $p$ would be killed by $\tau^{\eta x^2}$ by its upper scalar bound, contradicting \eqref{eq:no-wide-split}. The cap flag, with its shorter-width grades, is the required assertion.
\end{remark}

\begin{lemma}\label{lem:restrict-increment}
A legal single increment over an allowed base can be restricted to any internal open subinterval of its raw interval, with the same base. Each restricted divisor has formula size bounded independently of the total number of requested cuts.
\end{lemma}
\begin{proof}
Suppose the final height is $\nu$ and the desired subinterval is $(a,c)$. Intersect the embedding set of each basic term of the final divisor with the singleton of the changing embedding. Append to each retained minimum the two expressions
\begin{equation}\label{eq:restricted-formula}
 \nu-1+\tfrac12(1/a-1/u),\qquad
 \nu-1+\tfrac12(1/u-1/c).
\end{equation}
Take the minimum of the enlarged list, then positive part and ceiling, and finally the maximum over these terms and the base. On $(a,c)$ the new caps lie strictly between $\nu-1$ and $\nu$, so the height stays $\nu$. On the omitted part at least one cap is at most $\nu-1$, and the maximum restores the base. Elsewhere the old final divisor already agrees with the base. The new reciprocal coefficients are $\pm1/2$, the constants obey the bounds, and each new term introduces at most one crossing per integer height. The piece count therefore remains in $\mathcal R_1$.
\end{proof}

\subsection{The marked common denominator}

\begin{theorem}\label{thm:denominator}
Let $b$ be an allowed base and let
\[
 g=b+\One_{U,\sigma},\qquad f=b+\One_{V,\rho},
 \qquad \rho=\phi^r\sigma,\quad 0<r\le f_{\rm res}/2
\]
be two legal single steps, where $r$ is an internal integer. The old and new multiplicities are constant on each indicated raw interval. Put $S=V\cap p^{-r}U$. Then $b+\One_{S,\rho}$ is allowed, with the empty increment interpreted as zero, and at every micro width
\begin{equation}\label{eq:marked-denominator}
 \boxed{\quad Y_g(h)+Y_f(h)
           =Y_{b+\One_{S,\rho}}(h)+pY_b(h).\quad}
\end{equation}
The equality holds for the actual subobjects of $Y_b(h)$ with their original marking.
\end{theorem}
\begin{proof}
Write $Z=Y_b(h)$, $A=Y_g(h)$, $B=Y_f(h)$ and $T=Z/(A+B)$. If $S$ is empty, Lemma~\ref{lem:separation}, including endpoint contact, gives $T=0$, so $A+B=Z$. This includes $p^r>x^2$. Otherwise $P=p^r\le x^2$. Lemma~\ref{lem:restrict-increment} gives the required admissibility.

Choose a common normalized partition incorporating all base and window endpoints, of mesh at most $1/(4x^2)$. Every raw piece has width at most $1/4$. For a low piece $(a,c)=p^eI$ at $\rho$, its type is $\xi=(\phi^e\rho,I)$. A high piece of that type must have exponent congruent to $e+r$ modulo $f_{\rm res}$. Since $f_{\rm res}>2K_0$, $r\le f_{\rm res}/2$ and $0\le e\le K_0$, the only possible match is $(Pa,Pc)=p^{e+r}I$ at $\sigma$, with $e+r\le K_0$. The matched low pieces cover $S$ up to endpoints. On each such pair,
\begin{equation}\label{eq:cell-gap}
                              Pa-c\ge3/4.
\end{equation}
Realize each restricted piece independently over $b$. Each projection from the whole-step quotient onto a restricted quotient is epic by the lattice inclusions. The targets on one side are disjoint. By \cite[Lemma~13.7]{AI} the flat joint image splits into its coordinate intersections, so it is the entire target. Equality of lengths makes the column an isomorphism, retaining all maps from $Z$.

Put $L=Z/Y_{b+\One_{S,\rho}}(h)$. The kernel of $Z/B\to T$ splits along the marked low column. For each resulting coordinate $T_\xi$ of $T$, every map from a high piece of a different type vanishes. By the matrix property for internal sums \cite[Proposition~6.7]{AI}, the coordinate is a quotient of the matching high piece if present, and zero otherwise. Projection to the matched low coordinates is the map to $L$ followed by its own marked column isomorphism. Hence $Z\to T$ factors through $Z\to L$. On a matched coordinate the two slope bounds for the same small integer $p$ give
\begin{equation}\label{eq:common-image}
       \tau^{\eta c}T_\xi\subseteq pT_\xi
       \subseteq\tau^{\eta Pa}T_\xi\subseteq\tau^{\eta c}T_\xi.
\end{equation}
Fix a buffer and let $\psi(t)$ be the convex representative of $\len(\tau^tT_\xi)$ on this buffer. Put $q'=h+\eta Pa+\eta$. At micro precision $\psi(q')=0$ and the equal images in \eqref{eq:common-image} give
\begin{equation}\label{eq:base-chord}
 \frac{\eta(Pa-c)}{q'-\eta c}
    \bigl(\psi(\eta c)-\psi(q')\bigr)
       \le \psi(\eta c)-\psi(\eta Pa)=0 .
\end{equation}
The coefficient is $(Pa-c)/(h/\eta+Pa+1-c)$. Its reciprocal is controlled by \eqref{eq:cell-gap} and $Pa\le x^2$. Hence $\psi(\eta c)=0$. Positivity gives $pT_\xi=0$, and the marked columns give $pT=0$. We conclude that
\begin{equation}\label{eq:denominator-first}
                  Y_{b+\One_{S,\rho}}(h)+pZ\subseteq A+B.
\end{equation}

For the opposite inclusion fix matched low and high cells $(a,c)$ and $(Pa,Pc)$. Let $L_t,G_t$ be their actual quotients over $Y_b(t)$. Use the \emph{upper} low endpoint and set $w=\min(h,\eta c)$. By \eqref{eq:cell-gap}, $w<\eta Pa$, so $pG_w=0$. The low upper slope bound gives $\tau^wL_h\subseteq pL_h$ if $w=\eta c$, and the same inclusion holds if $w=h$ because $\tau^hL_h=0$. The marked first clip has kernel $\tau^wL_h$ on $L_h$ and commutes with $p$. It therefore induces
\begin{equation}\label{eq:modp-clip}
                           L_h/pL_h\simeq L_w/pL_w.
\end{equation}
Consider the actual marked epimorphisms
\begin{equation}\label{eq:two-residue-maps}
 Y_b(w)/pY_b(w)\longrightarrow G_w,\qquad
 Y_b(w)/pY_b(w)\longrightarrow L_w/pL_w.
\end{equation}
The high step $G_w$ has only type $\xi$ and length $w\mu(I)$ by \cite[Theorem~17.1]{AI}. This exhausts the type capacity of the common source by Proposition~\ref{prop:base-capacity}. The kernel of the first map has zero length at $\xi$ and therefore maps to zero in the second target, which has this type alone. Thus the second map factors through the first.

The map $Z\to G_w$ factors through $G_h$, so it kills the actual high-cell denominator and in particular $A$. By \eqref{eq:modp-clip}, the marked map $Z\to L_h/pL_h$ also kills $A$. It kills $B$ by the low-cell inclusion. This holds on every coordinate of the marked low column modulo $p$. Exactness of internal sums now shows that $Z\to L/pL$ kills $A+B$, giving
\begin{equation}\label{eq:denominator-second}
                    A+B\subseteq Y_{b+\One_{S,\rho}}(h)+pZ.
\end{equation}
The two inclusions prove the equality and the marked isomorphism $T\simeq L/pL$.
\end{proof}

\begin{corollary}\label{cor:window-law}
Under Theorem~\ref{thm:denominator}'s hypotheses, at every micro width
\begin{equation}\label{eq:window-law}
                         \len D=\int_S\min(h,\eta u)\,d\log u.
\end{equation}
The variable is the raw slope of the lower window. Two increments on different Frobenius orbits have zero defect. The same holds at a single embedding after removing the common raw portion.
\end{corollary}
\begin{proof}
On a low cell $(a,c)$, the scalar bounds give $\tau^{\eta c}L_h\subseteq pL_h\subseteq\tau^{\eta a}L_h$. Purity yields
\begin{equation}\label{eq:window-cell}
 \min(h,\eta a)\log(c/a)\le\len(L_h/pL_h)
                  \le\min(h,\eta c)\log(c/a).
\end{equation}
Refine the actual marked decomposition on $S$. For a nonempty $S$ and a raw mesh of size at most $\delta$, the difference between the two sums divided by $\eta$ is at most $\delta\log(\sup S/\inf S)$. Arbitrarily small controlled-positive $\delta$ identify the integral in the ordered residue field. Apply Theorem~\ref{thm:denominator} and \eqref{eq:length-identity}. The last assertions follow from Theorem~\ref{thm:zero} because after raw cancellation no normalized type occurs on both sides. At one embedding this uses $f_{\rm res}>2K_0$.
\end{proof}

\section{Rectangular bounds at arbitrary width}\label{sec:rectangle}

First remove the common requests at each raw position. At $(\rho,v)$ with $1<v<p$, enter each $0\le k\le K_0$ with multiplicity $(g-f)_+(\phi^{-k}\rho,p^kv)$ in the first list and $(f-g)_+(\phi^{-k}\rho,p^kv)$ in the second. Write $k_i,l_j$ for the respective entries and $r_\xi,s_\xi$ for the two list sizes on a constancy cell $\xi$. The two lists have no common exponent, but either list may contain repetitions. Set
\begin{equation}\label{eq:weights}
 \begin{aligned}
 w_{ij}(\rho,v)&=\eta v p^{\min(k_i,l_j)},&
 R_i&=\sum_jw_{ij},\\
 C_j&=\sum_iw_{ij},&
 S_*&=\sum_{i,j}w_{ij}.
 \end{aligned}
\end{equation}
Empty sums are zero. All expressions below use numerical lists. We need no admissibility assumption for positive differences or products. The integration operator $\mathcal I$ is defined in \eqref{eq:fold-integral}.

\begin{theorem}[The multiplicity rectangle]\label{thm:rectangle}
For all allowed divisors in the fixed system and every micro width,
\begin{equation}\label{eq:rectangle}
 \boxed{\quad
 \mathcal I\bigl(\min(h,S_*)\bigr)
 \ \le\ \len D\ \le\
 \mathcal I\!\left(
 \min\left\{\sum_i\min(h,R_i),\,\sum_j\min(h,C_j)\right\}
 \right).\quad}
\end{equation}
The minimum on the right is taken at each normalized point before integration. The assertions hold uniformly for the original internal extended families.
\end{theorem}

The rectangular refinement of two filtrations is classical; see \cite[Proposition~5]{Lambek}. The internal categorical forms we use are \cite[\S6.4, Lemma~13.5, Proposition~13.6]{AI}. The proof below adds the marked scalar estimates at each genuine specialization square, and controls their accumulated loss inside pure comparable quotients.

\subsection{The actual grid and its elementary square}

Take the legal residual flags of Lemma~\ref{lem:minflags}. Fix any controlled-positive $\epsilon<1/2$. Refine the common normalized partition by dividing $(1,p)$ into $\lceil(p-1)/\epsilon\rceil$ equal intervals and inserting all their endpoints. Subdivide the two flags at the preimages of the resulting cuts. Write
\begin{equation}\label{eq:grid}
 \begin{gathered}
 g_0=f_0=b,\qquad g_m=g,\quad f_n=f,\\
 Z_{ij}=Y_{\max(g_i,f_j)},\qquad
 A_i=Z_{i0},\quad B_j=Z_{0j},\qquad
 0\le i\le m,\quad0\le j\le n.
 \end{gathered}
\end{equation}
Here $m,n$ are grid sizes, distinct from the scale $M$. At a changing raw position of the first flag all divisors in the second flag equal $b$, and conversely. Every edge of \eqref{eq:grid} is therefore the prescribed single step over its own actual base. At each type we index the first list by its rows and the second by its columns. All-index inclusions follow from specialization monotonicity. Each comparable interval $Y_e/Y_d$ for $e\le d$ is the kernel of $X_h/Y_d\to X_h/Y_e$ between pure flats. Hence it is pure and flat by \cite[Theorem~6.12, Proposition~6.18]{AI}. Sums and intersections are computed as kernels and images in $X_h/C$. A prefix flag from zero to $m_*$ supplies type flags on that flat and its flat subquotients.

Before the fine mesh the counts belong to $\mathcal R_1$. The additional cut count is $O(1+p/\epsilon)$ in $\mathcal R_j$, and fixed products of all these counts are allowed. Each divisor in the grid is expressed using two prefixes and fixed minima and maxima. Its formula size remains independent of the number of fine cuts by Lemma~16.2 of \cite{AI}. A flag count in $\mathcal R_2$ in the auxiliary pack leaves the original formula bounds unchanged.

Fix a normalized type $\xi=(\rho,I)$ and use its logarithmic mass $\mu(I)$. The actual single-step flags in the grid give $Z/A$, $Z/B$ and $Z/C$ respective type lengths $r_\xi h\mu(I)$, $s_\xi h\mu(I)$ and $(r_\xi+s_\xi)h\mu(I)$. Applying additivity of type length to \eqref{eq:diagonal-exact} yields the stronger, typewise relation
\begin{equation}\label{eq:typewise-defect}
                    \ell_\xi(D)=\ell_\xi(T).
\end{equation}
Unlike an isomorphism assertion at each type, this identity only compares lengths.

\begin{lemma}\label{lem:square}
In one square let $U=Z_{i-1,j-1}$, $U_1=Z_{i,j-1}$, $U_2=Z_{i-1,j}$ and $P_d=U/U_d$ for $d=1,2$. If the two step types differ, then $U_1+U_2=U$. If they have the same type $\xi=(\rho,I)$ with $I=(a,c)$ and exponents $k\ne l$, put
\begin{equation}\label{eq:square-costs}
 \gamma^-=\eta p^{\min(k,l)}a,\qquad
 \gamma^+=\eta p^{\min(k,l)}c,\qquad
 z=\eta p^{\max(k,l)}a .
\end{equation}
For both $d=1,2$, there are actual inclusions
\begin{equation}\label{eq:square}
 \tau^{\gamma^+}P_d
 \subseteq (U_1+U_2)/U_d
 \subseteq \tau^{\gamma^-}P_d .
\end{equation}
For unequal types we use $\gamma^-=\gamma^+=0$, so the same inclusions hold.
\end{lemma}
\begin{proof}
The common quotient $W=U/(U_1+U_2)$ is a quotient of both step objects, so distinct types give zero. For equal types, raw cancellation gives $k\ne l$. The two scalar estimates for the same $p$ imply
\[
        \tau^{\gamma^+}W\subseteq pW\subseteq\tau^zW
                                      \subseteq\tau^{\gamma^+}W .
\]
Moreover $(z-\gamma^+)/\eta\ge p^{\min(k,l)}(2a-c)\ge1/2$. On a common buffer take the convex representative $G(t)$ of $\len(\tau^tW)$ and $q'=h+z+\eta$. At the prescribed precision $G(q')=0$ and
\[
 \frac{z-\gamma^+}{q'-\gamma^+}
       \bigl(G(\gamma^+)-G(q')\bigr)
 \le G(\gamma^+)-G(z)=0.
\]
The coefficient has controlled reciprocal. Positivity gives $\tau^{\gamma^+}W=0$, proving the left inclusion.

For the reverse inclusion use the \emph{lower} endpoint and set $w=\min(h,\gamma^-)$. The lower slope bound on either step gives $pP_d\subseteq\tau^{\gamma^-}P_d\subseteq\tau^wP_d$. Thus both marked epimorphisms $U\to P_d/\tau^wP_d$ factor through $U/(pU+\tau^wU)$. Each target has only type $\xi$ and length $w\mu(I)$ by purity. Their joint image has only this type and is a quotient of the flagged flat in Proposition~\ref{prop:base-capacity}. Its length is at most $w\mu(I)$. Both projections are epic and hence are isomorphisms. Taking the actual kernels on $U$ gives
\begin{equation}\label{eq:square-clipped-kernels}
                      U_1+\tau^wU=U_2+\tau^wU.
\end{equation}
This proves the right inclusion in \eqref{eq:square}, including $w=h$, when the rightmost image is zero. It uses no exchange of clipping with an arbitrary intersection.
\end{proof}

\begin{lemma}[Kernel depth in a pure source]\label{lem:pure-depth}
Let $u:P'\to P$ be a map between equal-length pure flats of width $h$. If its cokernel is killed by $\tau^a$, where $a\ge0$, then
\begin{equation}\label{eq:pure-depth}
      \ker u\subseteq\tau^{(h-a)_+}P',
                      \qquad\tau^a\ker u=0 .
\end{equation}
\end{lemma}
\begin{proof}
Set $s=\min(h,a)$, $t=h-s$, and $Q=\operatorname{im}u$. The hypothesis gives $\tau^sP\subseteq Q$. By purity of $P$, the kernel of $\tau^t$ on $Q$ is exactly $\tau^sP$, with the corresponding shifts understood. The chord identity for the equal-length pure flats $P',P$ gives
\[
 \begin{aligned}
 \len(\ker u\cap\tau^tP')
 &=\len(\tau^tP')-\len(\tau^tQ)\\
 &=\len(\tau^tP')-\len Q+\len(\tau^sP)
   =\len P'-\len Q=\len\ker u.
 \end{aligned}
\]
Positivity implies $\ker u\subseteq\tau^tP'$. Since $\tau^hP'=0$ and $a\ge s$, the annihilator bound follows. No purity of the image $Q$ is used.
\end{proof}

\subsection{Accumulation along a row}

For row $i$ define the actual images
\begin{equation}\label{eq:row-images}
 P_i=A_{i-1}/A_i,\qquad
 L_{ij}=(Z_{i-1,j}+A_i)/A_i\subseteq P_i,\qquad
 L_i=L_{in}.
\end{equation}
The epimorphism from $Z_{i-1,j-1}/Z_{i,j-1}$ to $L_{i,j-1}$ takes the middle term of \eqref{eq:square} to $L_{ij}$. Naturality yields
\[
 \tau^{\gamma^+_{ij}}L_{i,j-1}\subseteq L_{ij}
                          \subseteq\tau^{\gamma^-_{ij}}L_{i,j-1}.
\]
Set $R_i^\pm=\sum_j\gamma^\pm_{ij}$ and $C_j^\pm=\sum_i\gamma^\pm_{ij}$. Each $\gamma^\pm_{ij}/\eta$ is at most $x^2$. All sums of these displacements used below are therefore moderate, with controlled ratio to $\eta$, and admit common enlarged caps. The two internal lists $\tau^{\sum_{q>j}\gamma^\pm_{iq}}L_{ij}$ lie in one fixed $P_i$ and have consecutive inclusions in opposite directions. The endpoint rule \cite[Corollary~6.13]{AI} gives
\begin{equation}\label{eq:row-bounds}
                  \tau^{R_i^+}P_i\subseteq L_i\subseteq\tau^{R_i^-}P_i .
\end{equation}
The row map
\[
 u_i:\widehat P_i=Z_{i-1,n}/Z_{i,n}\longrightarrow P_i
\]
has image $L_i$. Both source and target are pure flats of length $h\mu_i$, where $\mu_i$ is the logarithmic length of the row cell. Consequently
\begin{equation}\label{eq:row-kernel}
 \mu_i\min(h,R_i^-)\le\len\operatorname{coker}u_i
                  \le\mu_i\min(h,R_i^+),\qquad
                  \tau^{R_i^+}\ker u_i=0.
\end{equation}

The two bounds for the length of the cokernel follow from \eqref{eq:row-bounds} and the pure chord identity. The annihilator bound follows by applying Lemma~\ref{lem:pure-depth} to $u_i$ with $a=R_i^+$.

\subsection{The loss from preceding rows}

Use comparable intervals and their inclusion-induced maps
\begin{equation}\label{eq:vertical-maps}
 V_i=A_i/Z_{i,n},\qquad F_{ij}:V_i\longrightarrow V_j\quad(i\ge j),
 \qquad\lambda_i=F_{i,i-1}.
\end{equation}
These pure flats have maps compatible for every ordered triple. The actual square shows
\begin{equation}\label{eq:kernel-cokernel-identities}
 \ker\lambda_i=(A_i\cap Z_{i-1,n})/Z_{i,n}=\ker u_i,\qquad
 \operatorname{coker}\lambda_i=P_i/L_i.
\end{equation}
Put $D_i=\ker F_{i0}=(A_i\cap B)/Z_{i,n}$. Then $D_0=0$, $D_m=D$ and $\operatorname{coker}F_{m0}=T$. Fix a type $\xi$. Set $d_q=R_q^+$ on rows of this type and $d_q=0$ elsewhere, and $\beta_i=\sum_{q\le i}d_q$. We claim that the following image vanishes in the exact quotient at $\xi$.
\begin{equation}\label{eq:prefix-annihilator}
                           \tau^{\beta_i}D_i={}_\xi0 .
\end{equation}
Fix $i$ and form $K_j^{(i)}=\ker F_{ij}$, $0\le j\le i$, inside the single flat $V_i$. Compatibility for every ordered triple gives a decreasing flag from $K_0^{(i)}=D_i$ to $K_i^{(i)}=0$. The map $F_{ij}$ embeds $K_{j-1}^{(i)}/K_j^{(i)}$ into $\ker\lambda_j=\ker u_j$. This kernel lies in the single-type object $\widehat P_j$, so it vanishes locally if row $j$ is of a different type. By \eqref{eq:row-kernel} we have $\tau^{d_j}K_{j-1}^{(i)}\subseteq_\xi K_j^{(i)}$ in either case. Thus the internal list
\[
                    \tau^{\sum_{j<q\le i}d_q}K_j^{(i)}
                      \qquad(0\le j\le i)
\]
has consecutive forward inclusions locally at $\xi$. Proposition~13.6 of \cite{AI} gives its endpoint inclusion, proving \eqref{eq:prefix-annihilator}. Every entry comes from fixed kernel and image constructions in $V_i$.

The image flag in $V_0$ computes $T$ with pieces
\[
            E_i=\operatorname{im}F_{i-1,0}/\operatorname{im}F_{i0}.
\]
The natural epimorphism $P_i/L_i=\operatorname{coker}\lambda_i\to E_i$ has kernel the image of $D_{i-1}$ under $V_{i-1}\to\operatorname{coker}\lambda_i$. Indeed the inverse image of $\operatorname{im}F_{i0}$ under $F_{i-1,0}$ is $D_{i-1}+\operatorname{im}\lambda_i$. Let $H_i$ be the inverse image of this kernel in $P_i$, so $E_i=P_i/H_i$. By \eqref{eq:prefix-annihilator} and purity of the source $V_{i-1}$,
\[
              D_{i-1}\subseteq_\xi
                   \tau^{(h-\beta_{i-1})_+}V_{i-1}.
\]
Here the kernel formula for purity is applied with exponent $\min(h,\beta_{i-1})$. Project to $\operatorname{coker}\lambda_i$ and take the inverse image in $P_i$. Exact localization and naturality of multiplication on an epimorphism give
\begin{equation}\label{eq:lifted-loss}
 L_i\subseteq H_i\subseteq_\xi
                   L_i+\tau^{(h-\beta_{i-1})_+}P_i.
\end{equation}
On a row of type $\xi$ the last inclusion is actual, since $P_i$ has this type alone. Applying \eqref{eq:row-bounds} and the pure chord formula yields
\begin{equation}\label{eq:successive-loss}
 \mu(I)\min\{R_i^-,(h-\beta_{i-1})_+\}
       \le\ell_\xi(E_i)\le\mu(I)\min(h,R_i^+).
\end{equation}
Other rows contribute zero at $\xi$. The lift through the pure $V_{i-1}$ is essential. An annihilator of $H_i/L_i$ alone would not imply \eqref{eq:lifted-loss}.

\subsection{Passage to the integral bounds}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rectangle}]
On each type cell sum only over its rows and columns, and put $S^\pm=\sum_iR_i^\pm=\sum_jC_j^\pm$. Replacing $R_i^-$ by $R_i^+$ in the lower bound of \eqref{eq:successive-loss} costs at most $\mu(I)(S^+-S^-)$. The modified sum telescopes, since
\[
 \min\{R_i^+,(h-\beta_{i-1})_+\}
                 =\min(h,\beta_i)-\min(h,\beta_{i-1}).
\]
Interchanging the axes gives a second upper bound for the same type length. Hence
\begin{equation}\label{eq:cell-rectangle}
 \begin{split}
 \mu(I)\{\min(h,S^+)-(S^+-S^-)\}
   &\le\ell_\xi(D)=\ell_\xi(T)\\
   &\le\mu(I)\min\left\{\sum_i\min(h,R_i^+),
                              \sum_j\min(h,C_j^+)\right\}.
 \end{split}
\end{equation}
On $I=(a,c)$, the endpoint values of $w_{ij}(v)$ are $\gamma^\pm_{ij}$. Each exponent list has size at most $L_0=(K_0+1)\lfloor M/100\rfloor$. Thus
\begin{equation}\label{eq:mesh-error}
          (S^+-S^-)/\eta\le L_0^2x^2\epsilon.
\end{equation}
Truncation and the minimum of the row and column sums do not enlarge this oscillation bound. Summing the logarithmic cell masses bounds each normalized error by $n_E\log p\,L_0^2x^2\epsilon$. This coefficient is controlled and independent of the mesh. The internal family clause of Proposition~13.6 in \cite{AI} justifies these type sums. A positive discrepancy in the ordered residue field would permit a smaller controlled-positive $\epsilon$, a contradiction. The actual $T$ is fixed throughout these refinements. Finally $\len D=\len T$ by Lemma~\ref{lem:defects-clips}, proving \eqref{eq:rectangle}.
\end{proof}

\section{Exact regimes and saturation}\label{sec:exact}

\begin{corollary}\label{cor:exact-regimes}
Use the residual lists and weights of \eqref{eq:weights}. If $\min(r_\xi,s_\xi)\le1$ on every type cell, with the choice of side allowed to vary, then at every micro width
\begin{equation}\label{eq:one-many}
                       \len D=\mathcal I\bigl(\min(h,S_*)\bigr).
\end{equation}
For arbitrary multiplicities, if $h\ge S_*(\rho,v)$ at every normalized point, then
\begin{equation}\label{eq:saturation-cost}
                            \len D=\mathcal I(S_*).
\end{equation}
More generally, \eqref{eq:one-many} holds if each cell satisfies at least one of the two hypotheses.
\end{corollary}
\begin{proof}
An empty list gives zero. With a single row its cost is $S_*$, and $\min(h,S_*)$ is no larger than the sum of the clipped column costs. The single-column case is symmetric. If $h\ge S_*$, all row and column costs are at most $h$, so the two integrands in Theorem~\ref{thm:rectangle} both equal $S_*$. In either case the two integrands agree pointwise, which also proves the last assertion.
\end{proof}

\subsection{Displacement inside one actual graded piece}

We give a direct proof of \eqref{eq:one-many} under the single-request hypothesis. Use the refined flags of \eqref{eq:grid}. Fix a type $\xi=(\rho,I)$ with $I=(a,c)$ and suppose the first side has one residual request of exponent $k$ there. In $U=Z/A$ let $G_-\supseteq G_+$ be the successive flag terms bracketing the unique piece of this type and put $E_\xi=G_-/G_+$. Both $U/G_-$ and $G_+$ have zero $\xi$-length. Along the other flag $B_0=Z\supseteq\cdots\supseteq B_n=B$, set
\begin{equation}\label{eq:single-piece-images}
 \begin{gathered}
 Q_i=B_{i-1}/B_i,\qquad L_i=(B_i+A)/A,\\
 S_i=((L_i\cap G_-)+G_+)/G_+\subseteq E_\xi .
 \end{gathered}
\end{equation}
Each $L_i$ is the image of $B_i/C\to U$ between flagged flats. The compatible arrows $L_i\leftarrow L_i\cap G_-\to S_i$ become isomorphisms at $\xi$, since their kernels and cokernels are subquotients of $U/G_-$ or $G_+$. Thus $\ell_\xi T=\len(E_\xi/S_n)$. The object
\[
                 (L_{i-1}\cap G_-)/(L_i\cap G_-)
\]
embeds into $L_{i-1}/L_i$ and maps onto $S_{i-1}/S_i$. Since $L_{i-1}/L_i$ is a quotient of $Q_i$, the piece $S_{i-1}/S_i$ is a subquotient of both $Q_i$ and $E_\xi$. A nonmatching step therefore gives $S_i=S_{i-1}$.

On a matching step of exponent $l$, use $\gamma^\pm$ from \eqref{eq:square-costs}. The scalar bounds on $S_{i-1}/S_i$ and the convexity argument in Lemma~\ref{lem:square} give $\tau^{\gamma^+}S_{i-1}\subseteq S_i$. For the reverse inclusion put $Y=B_{i-1}$ and $w=\min(h,\gamma^-)$. Since $pQ_i\subseteq\tau^{\eta p^l a}Q_i\subseteq\tau^w Q_i$, the original projection induces a marked epimorphism
\[
             J=Y/(pY+\tau^wY)\longrightarrow Q_i/\tau^wQ_i .
\]
Its kernel is the image of $B_i$, since the inverse image of $\tau^w Q_i$ in $Y$ is $B_i+\tau^wY$. The source capacity at $\xi$ and target length are both $w\mu(I)$, by Proposition~\ref{prop:base-capacity} and purity. Thus its kernel has zero $\xi$-length. Projection onto $L_{i-1}$ induces an epimorphism
\[
             J\longrightarrow L_{i-1}/(pL_{i-1}+\tau^wL_{i-1}).
\]
The first kernel maps onto the image of $L_i$, so $L_i\subseteq_\xi pL_{i-1}+\tau^wL_{i-1}$. Transfer this inclusion to the $S_i$ via the compatible isomorphisms in the exact type quotient. On the actual equivariant subobject $S_{i-1}$ of $E_\xi$, the lower slope bound gives $pS_{i-1}\subseteq\tau^{\eta p^ka}S_{i-1}\subseteq\tau^wS_{i-1}$. Thus $S_i\subseteq_\xi\tau^w S_{i-1}$. This inclusion is actual since $E_\xi$ has only type $\xi$. If $w=h$, the images for $w$ and $\gamma^-$ both vanish. We obtain
\begin{equation}\label{eq:single-piece-shift}
 \tau^{\gamma^+}S_{i-1}\subseteq S_i
                              \subseteq\tau^{\gamma^-}S_{i-1}.
\end{equation}
On the possibly mixed $L_{i-1}$ we used only the small label action of $p$. The slope test was on $S_{i-1}$. Denote the two displacements at step $i$ by $\gamma_i^\pm$, setting both to zero on a nonmatching step. Since $S_0=E_\xi$, the endpoint rule of \cite[Corollary~6.13]{AI} for the lists $\tau^{\sum_{q>i}\gamma_q^\pm}S_i$ inside this one flat gives
\begin{equation}\label{eq:single-piece-total}
             \tau^{\sum_i\gamma_i^+}E_\xi\subseteq S_n
                                 \subseteq\tau^{\sum_i\gamma_i^-}E_\xi.
\end{equation}
The two sums of displacements are the upper and lower endpoint values of $S_*$ on $I$. Purity of $E_\xi$ now bounds $\ell_\xi T$ between these two values clipped at $h$ and multiplied by $\mu(I)$. Exchange the sides on cells where the other side has a single request. If one side is empty, $T$ has zero length at that type. Summation and \eqref{eq:mesh-error} prove \eqref{eq:one-many}. All matching requests, including repeated exponents, accumulate in one marked graded piece before truncation.

\subsection{A conservative finite-width threshold}

\begin{corollary}\label{cor:coarse-threshold}
Choose legal flags from $b$ to $g,f$, split at the raw constancy endpoints of $b$ and the respective target, and discard only combinatorially stationary steps. Let $r,s\in\mathcal R_1$ be their numbers of steps, with multiplicity, before any fine normalized mesh. If either is zero, $D=0$. For $r,s>0$ we have
\begin{equation}\label{eq:coarse-threshold}
             h\ge rs\eta x^2\quad\Longrightarrow\quad
                          \len D=\mathcal I(S_*).
\end{equation}
This threshold is itself an allowed micro width. It depends on the coarse flags, while $\mathcal I(S_*)$ does not.
\end{corollary}
\begin{proof}
A coarse step at one fixed embedding contributes at most one exponent to a normalized point, since $f_{\rm res}>2K_0$. There are at most $rs$ pairs, each of weight at most $\eta x^2$. Thus $S_*\le rs\eta x^2$, and Corollary~\ref{cor:exact-regimes} applies. Since the counts lie in $\mathcal R_1$, $rsx^2$ is controlled-positive in both packs.

We also give a proof by two compositions on the actual coarse grid. Let $(P_i)_{0\le i\le n}$ be an internal family of pure flats of equal width $h$ and equal length, with $n$ an allowed count. Use internal maps $F_{ij}:P_i\to P_j$ for $i\ge j$, with $F_{ii}=1$ and $F_{jk}F_{ij}=F_{ik}$ for every $i\ge j\ge k$. Suppose each neighbouring cokernel is killed by $\tau^a$, where $a\ge0$ and $na$ is moderate. For fixed $i$, consider the internal list in $P_0$
\[
              \tau^{(i-j)a}\operatorname{im}F_{j0},
                    \qquad 0\le j\le i.
\]
The inclusion $\tau^aP_{j-1}\subseteq\operatorname{im}F_{j,j-1}$ gives consecutive forward inclusions after applying $F_{j-1,0}$ and the remaining shift. The endpoint rule therefore gives
\[
                      \tau^{ia}P_0\subseteq\operatorname{im}F_{i0}.
\]
If $na\le h$, the pure kernel estimate of \eqref{eq:row-kernel} implies
\[
 \ker F_{i-1,0}\subseteq\tau^{h-(i-1)a}P_{i-1}
          \subseteq\tau^aP_{i-1}\subseteq\operatorname{im}F_{i,i-1}.
\]
Thus $F_{i-1,0}$ induces an isomorphism
\[
 \operatorname{coker}F_{i,i-1}
      \simeq \operatorname{im}F_{i-1,0}/\operatorname{im}F_{i0}.
\]
Additivity in the image flag in $P_0$ gives
\begin{equation}\label{eq:composition-additivity}
 \len\operatorname{coker}F_{n0}
             =\sum_{i=1}^n\len\operatorname{coker}F_{i,i-1}
                        \qquad(na\le h).
\end{equation}
Without this width condition the same arrows yield only the upper inequality. All maps and lists are given at every ordered index, so this argument uses the internal endpoint rule.

Write $\mathcal U_{ij}=Y_{\max(g_i,f_j)}$ for the coarse grid, $0\le i\le r$, $0\le j\le s$. Its elementary common quotients
\[
 W_{ij}=\mathcal U_{i-1,j-1}/
                       (\mathcal U_{i-1,j}+\mathcal U_{i,j-1})
\]
are killed by $\tau^{\eta x^2}$. Decompose each original step by its marked restricted-window column as in Theorem~\ref{thm:denominator}. At each type there is at most one piece on each side. The kernel of either projection onto $W_{ij}$ splits along its column, and unmatched coordinates vanish. Each matching coordinate is a quotient of the common quotient of the two restricted steps over the same base. By Lemma~\ref{lem:square} it is killed by $\tau^{\gamma^+}$ with $\gamma^+\le\eta x^2$. For the length of the whole common quotient use Corollary~\ref{cor:window-law}, interchanging the two steps if necessary. This gives the integral of the corresponding pair cost clipped at $h$.

First fix $j$ and take $P_i=\mathcal U_{i,j-1}/\mathcal U_{ij}$ along the first axis. These pure flats have equal length, since the same vertical increment occurs over each base. Their neighbouring cokernels are $W_{ij}$. The composite cokernel is killed by $\tau^{r\eta x^2}$ and has length $\sum_i\len W_{ij}$ by \eqref{eq:composition-additivity} when $r\eta x^2\le h$. Next take $P'_j=\mathcal U_{0j}/\mathcal U_{rj}$ along the second axis. These comparable quotients are pure and have equal length by independence of the horizontal increment. The neighbouring cokernel at $j$ is the preceding composite cokernel,
\[
                  \mathcal U_{0,j-1}/
                   (\mathcal U_{0,j}+\mathcal U_{r,j-1}).
\]
All maps in both families come directly from the grid inclusions. The second composite has cokernel $T$. At $h\ge rs\eta x^2$, a second use of \eqref{eq:composition-additivity} gives
\[
                 \len D=\len T=\sum_{i,j}\len W_{ij}=\mathcal I(S_*).
\]
For the last equality, every square is saturated at this width. At each normalized position, counting the matching pairs of coarse steps with multiplicity gives exactly the sum defining $S_*$. This proves the threshold without assuming pairwise additivity at arbitrary width.
\end{proof}

\section{Examples and the remaining range}\label{sec:examples}

All examples in this section lie in the original system with $K=\mathbb Q$, $q=3$ and $p=2$, in either fixed pack. Fix $\rho\in\Sigma$ and put $H=h/\eta$. In this section $\delta(H)$ denotes the normalized defect for the pair under discussion. Set
\begin{equation}\label{eq:example-windows}
 W_k=\One_{(2^k,2^{k+1}),\,\phi^{-k}\rho},\qquad 0\le k\le4,
 \qquad \delta(H)=\len D/\eta.
\end{equation}
The embeddings here are distinct because $f_{\rm res}>2K_0$, and all window endpoints are below $x^2$. The windows are legal basic divisors.

\subsection{The complete double-window curve}

For $g=W_1$, $f=W_0$, Corollary~\ref{cor:window-law} gives
\begin{equation}\label{eq:T1}
 \delta(H)=\int_1^2\min(H,v)\,d\log v
 =\begin{cases}
       H\log2,&0<H\le1,\\
       H-1+H\log(2/H),&1<H<2,\\
       1,&H\ge2.
   \end{cases}
\end{equation}
For $1<H<2$ split the integral at $v=H$ to obtain $\int_1^H\,dv$ and $H\int_H^2 d\log v$. The formulas agree at both endpoints. By \eqref{eq:length-identity} the directed length in either direction is $\eta(H\log2-\delta(H))$. After division by $\eta$ this is $\int_1^2(H-v)_+\,d\log v$, positive precisely when the residue of $H$ exceeds $1$. At and below this threshold the two actual lattices coincide. The defect saturates at $\eta$ when $H\ge2$.

\begin{figure}[tbp]
 \centering
 \includegraphics[width=.91\textwidth]{width-law.pdf}
 \caption{The double-window defect $\delta(H)$, the directed length divided by $\eta$, and their sum $H\log2$. The transition occurs at $H=1$ and saturation at $H=2$.}
 \label{fig:width}
\end{figure}

The same folded counts need not determine the value at larger widths. Both pairs $(W_1,W_0)$ and $(W_2,W_1)$ have folded counts one against one throughout $(1,2)$ at $\rho$. At $H=2$ their normalized defects are respectively $1$ and $2\log2$. For the latter pair the lower raw slope is $2v$, so its integrand is $\min(2,2v)=2$. The exponents retained in \eqref{eq:weights} therefore carry information beyond the two folded multiplicities.

For partial overlap, put $\sigma=\phi^{-1}\rho$, keep $g=\One_{(2,4),\sigma}$ and take $f=\One_{(3/2,5/2),\phi\sigma}$. The matching low interval is $S=(3/2,2)$. At $H=1$ one obtains
\begin{equation}\label{eq:T2}
             \len D=\eta\log(4/3),\qquad
             \len((A+B)/B)=\eta\log(5/4).
\end{equation}
The second equality subtracts the defect from $\eta\log(5/3)$. For $H\ge2$ the defect is $\eta/2$. Replacing the low window by $(2,3)$ gives contact only: $S$ is empty, the defect is zero at every width, and the directed length is $h\log(3/2)$.

\subsection{Multiplicity and addition before truncation}

For a short-width many-against-many example, let
\[
             g=\max(W_1,W_2),\qquad f=\max(W_0,W_3,W_4).
\]
Their raw supports are disjoint. The folded counts are two and three on the same normalized band. Thus for $0<H\le1$,
\begin{equation}\label{eq:T3}
           \len D=2h\log2,\qquad
           \len((A+B)/B)=h\log2,\qquad
           \len((A+B)/A)=0.
\end{equation}
This also illustrates why the overlap uses the smaller residual multiplicity, rather than merely recording whether both lists are nonempty.

Next take $g=W_0$ and $f=\max(W_1,W_2)$. Each interaction has weight $\eta v$, and both act on the same single piece. Hence
\begin{equation}\label{eq:two-high}
 \delta(H)=\int_1^2\min(H,2v)\,d\log v,\qquad
 \delta(3)=1+3\log(4/3).
\end{equation}
Splitting at $v=3/2$ proves the last equality. Summing two separately truncated single-pair answers would instead give $2$, which is strictly larger. At $H=1$ that invalid sum would even exceed the entire normalized first-side length $\log2$.

Repeated exponents can also be realized by legal rounded tents. At $\phi^{-1}\rho$ put
\begin{equation}\label{eq:repeated-tent}
 L_1(u)=\left\lceil
       \left(\min\left\{5-\frac{10}{u},\frac{28}{u}-7,
                                   \frac43+\frac1{3u}\right\}\right)_+
                  \right\rceil ,
\end{equation}
and put it equal to zero elsewhere. Its support is $(2,4)$, with height two exactly on $(5/2,7/2)$ and height one on the remaining interior. The coefficient and support bounds in Definition~\ref{def:divisor} hold. For $g=W_0$ and $f=L_1$, the normalized opposing multiplicity is $1+\One_{(5/4,7/4)}(v)$. Therefore
\begin{equation}\label{eq:repeated-value}
       \delta(3)=1+3\log(7/6).
\end{equation}
Indeed the linear portions on $(1,5/4)$, $(5/4,3/2)$ and $(7/4,2)$ contribute $1/4+1/2+1/4=1$, and the clipped portion contributes $3\log(7/6)$. Multiplicity two is supplied by the displayed allowed formula, not by an assumed rectangular double step.

\subsection{A nonzero base and two interior cutoffs}

At $\phi^{-1}\rho$ define the legal basic divisor
\begin{equation}\label{eq:mixed-tent}
 L_2(u)=\left\lceil
       \left(\min\left\{6-\frac{12}{u},\frac{24}{u}-6,
                                   \frac43+\frac1{3u}\right\}\right)_+
                  \right\rceil ,
\end{equation}
zero elsewhere, and take
\[
                 g=\max(W_2,W_4),\qquad f=\max(L_2,W_3,W_4).
\]
The common raw base is $b=W_4$. The first two terms in \eqref{eq:mixed-tent} are simultaneously positive exactly on $(2,4)$ and simultaneously greater than one exactly on $(12/5,24/7)$. The last cap lies strictly between one and two there, so the formula has height at most two. After removing $b$, let $r(k),s(k)$ count the occurrences of exponent $k$ on the two sides at $(\rho,v)$. The only nonzero counts and the resulting total cost are
\begin{equation}\label{eq:mixed-counts}
 \begin{gathered}
 r(2)=1,\qquad s(1)=1+\One_{(6/5,12/7)}(v),\qquad s(3)=1,\\
 S_*(\rho,v)=\eta v\bigl(6+2\cdot\One_{(6/5,12/7)}(v)\bigr).
 \end{gathered}
\end{equation}
Each opposing exponent $1$ contributes $2\eta v$, and exponent $3$ contributes $4\eta v$, since the single exponent on the first side is $2$. At $H=11$ the two cutoffs lie in different cells, with
\[
                    1<6/5<11/8<12/7<11/6<2.
\]
Evaluating \eqref{eq:one-many} gives
\begin{equation}\label{eq:mixed-value}
 \begin{split}
 \delta(11)
 &=6(6/5-1)+8(11/8-6/5)+11\log\frac{12/7}{11/8}\\
 &\quad+6(11/6-12/7)+11\log\frac{2}{11/6}\\
 &=\frac{116}{35}+11\log\frac{1152}{847}.
 \end{split}
\end{equation}
The residual raw degrees are $\log2$ and $\log(40/7)$. Subtracting \eqref{eq:mixed-value} as in \eqref{eq:length-identity} yields
\begin{align}
 \len((A+B)/B)/\eta&=11\log(605/144)-116/35,\label{eq:mixed-forward}\\
 \len((A+B)/A)/\eta&=11\log(847/576)-116/35.\label{eq:mixed-reverse}
\end{align}
For $0<H\le6$ the defect is $H\log2$ after division by $\eta$. For $H\ge96/7$ it saturates at $246/35$. At $H=11$, each individual pair has density at most $4v<8$ and would already be saturated. Adding those individual answers gives $246/35$, strictly above \eqref{eq:mixed-value}. The example thus tests a nonzero common base, a repeated exponent, both orders relative to the pivot, and two internal truncation points.

\subsection{The remaining intermediate-width problem}

Theorem~\ref{thm:thin} determines the entire comparison at $h\le\eta$, and Theorem~\ref{thm:zero} determines vanishing at every width. Theorems~\ref{thm:denominator} and \ref{thm:rectangle}, together with Corollary~\ref{cor:exact-regimes}, identify actual denominators for two increments and exact values in the stated wider-width regimes. These statements all concern one fixed original source system and the same micro precision.

For several residual requests on both sides of one normalized type, the exact value at general intermediate width remains undetermined. The bounds \eqref{eq:rectangle} hold throughout, and \eqref{eq:saturation-cost} gives the value once the width reaches the stated threshold. In the proof, \eqref{eq:lifted-loss} controls but does not compute the image of the earlier defect in the next cokernel. Declaring either rectangular bound to be a universal equality would require further information about that actual image. Neither the folded counts alone nor pairwise addition supplies it. The general intermediate-width classification is therefore separate from the results proved here.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}